\documentclass[11pt,a4paper]{article}
\usepackage[left=25mm,right=25mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,graphicx}
\usepackage{fancyhdr}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Prescribing degree-eight neighborhoods in minimal K4-free Ramsey graphs for triangles},pdfauthor={Claudio Mattioni}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathcal F}
\newcommand{\pat}{\mathcal P}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\nbgraph}[1]{G[N_G(#1)]}

\title{\vspace{-1.85em}\bfseries Prescribing degree-eight neighborhoods in\\[2pt]
minimal $K_4$-free Ramsey graphs for triangles}
\author{Claudio Mattioni}
\date{Research draft \quad 27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Bikov listed seven possible neighborhoods of degree-eight vertices in minimal $K_4$-free $(3,3)$-Ramsey graphs. We prove that all seven occur, even simultaneously in a single color class of a six-chromatic graph. More precisely, we characterize the multisets that can occur as the complete list of neighborhoods of such a class. One type has weight two, the others have weight one, and the total must be at least six. In every feasible case the vertices of the class can be placed arbitrarily far apart. We also determine exactly which degree lists can occur in a color class when minimality is omitted. The proof uses a five-colorable pattern gadget, a chain of constraints on pairs of edges, and small finite classifications with independently checkable certificates.
\end{abstract}

\section{Results}

Write $G\to(3,3)$ if every red--blue coloring of $E(G)$ contains a monochromatic triangle. All graphs are finite, simple and undirected. Set
\[
  \F=\{G:K_4\not\subseteq G,\ G\to(3,3)\}.
\]
A graph in $\F$ is \emph{minimal} if no proper subgraph belongs to $\F$. We call an edge coloring with no monochromatic triangle \emph{admissible}. Every graph in $\F$ has chromatic number at least six, since a proper five-coloring would pull back an admissible edge coloring of $K_5$.

Bikov~\cite[Theorem 8.2]{Bikov} proved that every minimal graph in $\F$ has minimum degree at least eight and gave seven possibilities for the graph $\nbgraph{x}$ induced by the neighbors of a vertex $x$ of degree eight. Denote these graphs by $U_1,\ldots,U_7$ in the order of Figure~\ref{fig:seven}. We use our own numbering. In particular $U_1$ is an eight-cycle with two chords joining opposite pairs, whose four endpoints alternate with the other four vertices around the cycle.

\begin{theorem}\label{th:main}
Let $m_1,\ldots,m_7$ be nonnegative integers. There is a minimal $G\in\F$ with a proper six-coloring having a class $X$ consisting of exactly $m_i$ vertices with neighborhood $U_i$ for each $i$, and no other vertices, if and only if
\[
                 2m_1+m_2+\cdots+m_7\ \ge\ 6.
\]
For every prescribed integer $L\ge1$ we can additionally require the distance between any two vertices of $X$ to be at least $L$.
\end{theorem}

The number six in this criterion comes from the six admissible edge colorings of $K_5$ up to reversal. The weight of a neighborhood counts how many of these a single vertex can rule out. A chain of constraints makes each vertex indispensable even when the total weight is much larger than six.

\newpage
\begin{figure}[t]
\centering
\includegraphics[width=.94\linewidth]{graphs.pdf}
\caption{The seven neighborhoods, with vertex numbers used in Table~\ref{tab:u}. Dashed edges belong to the graphs. They will be used to connect consecutive parts of the construction. Crossings are not vertices.}
\label{fig:seven}
\end{figure}

For example, in a minimal graph a class of three degree-eight vertices must have three copies of $U_1$. A class with one copy of each of the seven types is possible. For any $r\ge1$, we can prescribe exactly $r$ copies of \emph{each} type and demand any given minimum distance in the ambient graph. Theorem~\ref{th:main} also gives $\min\{\delta(G):G\in\F,\ G\text{ minimal}\}=8$.

Our second result concerns the degrees themselves. For a nonnegative integer $d$ put
\[
 b(d)=
 \begin{cases}
 0& d\le 7,\\
 2& d=8,\\
 3& d=9,\\
 6& d\ge 10.
 \end{cases}
\]
\begin{theorem}\label{th:degrees}
A list $d_1,\ldots,d_m$ of nonnegative integers is the full list of degrees of a color class in some proper six-coloring of some $G\in\F$ if and only if $\sum_i b(d_i)\ge6$.
\end{theorem}

\begin{corollary}\label{co:optimal}
For a class of size $m\ge1$ the minimum possible largest degree is $10$ for $m=1$, $9$ for $m=2$, and $8$ for $m\ge3$. These values hold also for minimal graphs. If $G\in\F$ and $G-x$ is five-colorable, then $d_G(x)\ge10$. At equality, in every proper five-coloring of $G-x$ each color occurs twice on $N_G(x)$, and $x$ lies on exactly $18$, $19$ or $20$ triangles. All three possibilities occur in minimal graphs.
\end{corollary}

The degree-list assertion allows vertices of degree below eight in a nonminimal graph. For a minimal graph our exact multiset result concerns classes all of whose vertices have degree eight. The distinction matters because passing to a minimal subgraph can discard vertices and can change the induced neighborhoods of those that survive.

\newpage
\section{Forcing the patterns of a five-coloring}\label{sec:forcing}

\paragraph{Context.}
The minimum order of a graph in $\F$ is the edge Folkman number $F_e(3,3;4)$, finite by Folkman's theorem~\cite{Folkman}. Six-chromatic examples follow from the construction of Ne\v{s}et\v{r}il and R\"odl~\cite{NR}, as noted in~\cite[p.~3]{XLR}. Boyadzhiyska, Clemens and Gupta~\cite{BCG} developed pattern gadgets to study the abundance of vertices of small degree in minimal Ramsey graphs. We require simultaneous control of clique number, chromatic number and the exact induced neighborhoods. For this we specialize the partite argument of~\cite{M} to a fixed proper five-coloring. We give all details, including the forcing step specific to five colors.

\paragraph{Patterns.}
Let $C=\{0,1,2,3,4\}$. In an admissible coloring of $K_5$ no vertex has three incident edges of the same color. Hence the red and blue graphs are complementary five-cycles. Up to exchanging red and blue the six patterns $\pat=\{p_0,\ldots,p_5\}$ have the following red cycles, in order, with the return to $0$ understood.
\[
  01234,\qquad 01243,\qquad 01324,\qquad
  01342,\qquad 01423,\qquad 01432.
\]
Write $p(ij)$ for the color of the pair $ij$ in a chosen representative. Two facts will be useful. First, for any pair $ij$ a third label $k$ sees both $i$ and $j$ in the color opposite to $p(ij)$, by the five-cycle in that color. Second, the restriction to any four labels determines the entire coloring, since every vertex has red degree two.

\begin{lemma}[Five-colorable pattern gadget]\label{lem:force}
Let $B$ be $K_4$-free with a proper coloring $c:V(B)\to C$. There is a finite $K_4$-free graph $W$ containing $B$ as an induced subgraph, with a proper five-coloring extending $c$, such that the restrictions to $B$ of admissible edge colorings of $W$ are exactly
\[
             ab\longmapsto p(c(a)c(b))\qquad (ab\in E(B))
\]
and their global color reversals, for $p\in\pat$.
\end{lemma}

\begin{proof}
Use outside vertex types $(i,S)$, where $i\in C$ and $S$ is empty, a singleton in $B$, or the endpoints of an edge of $B$, with $i\notin c(S)$. The vertex has color $i$ and is joined to exactly $S$ in $B$. Call its edges into $B$ \emph{rays}. Two types are a permitted pair when their first coordinates differ and their sets intersect in an independent set. Three types are a permitted triple when all three pairs are permitted and the three sets have empty common intersection.

A typed graph is \emph{legal} if it is $K_4$-free and all its edges and triangles use permitted pairs and triples. Attaching a legal graph to $B$ by its rays preserves $K_4$-freeness. Indeed, a four-clique with one, two or three outside vertices is ruled out, respectively, by the size of $S$, the pair condition or the triple condition. The first coordinates give the required extension of $c$.

Start with a disjoint union $D_0$ of a vertex for each type, an edge for each permitted pair and a triangle for each permitted triple. We enlarge this legal graph so that every edge coloring after attachment admits a copy of $D_0$ with constant ray-color vector for each type and constant edge color for each permitted pair. This is the partite method, cf.~\cite[Lemma 2.2]{EHN}.

\smallskip\noindent
\emph{One type.}
In a current graph $D$ let $A$ be the set of vertices of one type $(i,S)$. Take an independent pool of $2^{|S|}(|A|-1)+1$ vertices of that type. For each injection of $A$ into the pool attach a fresh copy of the rest of $D$ with just the incidences of $D$ to the image. Pigeonholing the ray vectors gives a copy with the desired uniformity.

\smallskip\noindent
\emph{One pair.}
Let $F$ be the bipartite graph on the two type classes $A,A'$ of a permitted pair. Its edge set is nonempty by construction. Take the coordinatewise product on $A^h,(A')^h$, where $h$ is a Hales--Jewett number for two colors and alphabet $E(F)$~\cite{HJ}. Each edge is a word. On a combinatorial line the fixed coordinates specify edges, and a nonempty set of variable coordinates uses one common letter. This gives an induced copy of $F$. For a vertex on either side take the corresponding endpoint of each fixed edge and the vertex itself in every variable coordinate. A variable coordinate preserves distinctness and nonedges. Attach a fresh copy of the rest of $D$ to each such image as before. A monochromatic line gives the required copy for the pair.

Both base graphs are legal. A clique meeting an attached piece is contained in its copy of $D$ since the attachment is induced and different pieces have no edges between them. Apply one enlargement per type and per permitted pair, then attach the result to $B$ to obtain $W$. Extract the copies in reverse order. Restriction preserves each uniformity already achieved.

\smallskip\noindent
\emph{Reading the colors.}
In an admissible coloring the resulting uniform entries pass every triangle test witnessed by $D_0$ and $B$. The five empty types give a table for an admissible $K_5$, with pattern $p$ up to reversal. This is a table of colors, with no assertion that a five-clique occurs in $W$. Replacing one empty type by any type of the same first coordinate still gives all ten triangle tests. Uniqueness from four labels therefore fixes its colors to all other empty types. For a permitted pair, a third empty type in the common opposite color now forces its color to be $p(ij)$.

Fix $b\in B$. Use the four types $(i,\{b\})$ for $i\ne c(b)$. Every pair has its prescribed pattern color. Their triples already have admissible colors by the pattern, even though a common neighbor $b$ prevents testing those exterior triples directly. All triangles with $b$ are tested. Thus the four ray colors are forced by uniqueness on $K_5$. Replacing one singleton type by $(i,\{a,b\})$ whenever available proves the same for its ray to $b$, and likewise to $a$. Finally, for an edge $ab$ take the doubleton type with first coordinate a common opposite-color neighbor of $c(a),c(b)$. Its rays force the color of $ab$. Conversely every stated pattern extends by pulling back along the coloring of $W$.
\end{proof}

\subsection*{A completion criterion}

Let $N$ be triangle-free with a proper coloring $c$ into $C$. A pattern $p$ \emph{blocks} $(N,c)$ if there is no red--blue assignment $s$ on $V(N)$ such that
\begin{equation}\label{eq:spoke}
     s(u)=s(v)=p(c(u)c(v)) \quad\text{never holds for }uv\in E(N).
\end{equation}
Let $D(N,c)\subseteq\pat$ consist of the blocking patterns. Exchanging both colors preserves the test. The interpretation is that $s(u)$ colors a spoke $xu$ at a new vertex $x$. If one label is absent, its edges to the other labels in the pattern supply a valid spoke assignment, so $D$ is empty.

\begin{proposition}\label{prop:cover}
Let $B,c$ be as in Lemma~\ref{lem:force}. Add an independent set $X$ with prescribed neighborhoods $S_x\subseteq V(B)$ inducing triangle-free graphs. There is a graph $G\in\F$ containing this configuration as an induced subgraph, with no further neighbors of $X$ and a proper five-coloring of $G-X$ extending $c$, if and only if
\[
               \bigcup_{x\in X} D(B[S_x],c|_{S_x})=\pat.
\]
\end{proposition}

\begin{proof}
A missed pattern pulls back to $G-X$ and extends independently over all the stars by~\eqref{eq:spoke}. For sufficiency add the stars to $W$ from Lemma~\ref{lem:force}. The neighborhoods rule out four-cliques through $X$, and every admissible coloring on $W$ is blocked at some star. In fact the possible restrictions to $B$ are exactly the pullbacks of patterns outside the union, with both orientations allowed.
\end{proof}

We will also use this last construction when the union is proper. If a neighborhood edge is deleted, every original pullback still works on the remaining edges of $W$. It suffices to solve the spoke tests on the reduced neighborhoods to exhibit an admissible coloring. The same applies to a deleted spoke, which removes one vertex from the corresponding test.

\newpage
\section{The finite neighborhood calculation}\label{sec:local}

Identify two labeled graphs when an isomorphism carries one vertex labeling to the other up to a permutation of $C$. In tables a string gives the labels at vertices $0,1,\ldots$ in order and a two-digit word denotes an edge. A \emph{spare edge} for a labeling is one whose deletion leaves $D$ unchanged. We write pattern sets by their indices.

\begin{lemma}\label{lem:census}
Among triangle-free graphs on $d$ vertices with a proper labeling into $C$, the maximum of $|D|$ is $b(d)$. For $d=8,9,10$ the complete lists at the maximum are respectively $P$, $Q_1,\ldots,Q_6$ and $T_1,T_2,T_3$ of Table~\ref{tab:p}. The underlying graph of $P$ is $U_1$.
\end{lemma}

\begin{table}[h]
\centering\small
\caption{Maximizers. The sets $D$ are the first $2$, $3$, or $6$ patterns respectively.}
\label{tab:p}
\medskip
\begin{tabular}{@{}lll@{}}
\toprule
Type&Labels&Edges\\
\midrule
$P$ &\code{01111234}&\code{01 04 05 17 25 26 35 37 46 67}\\
\midrule
$Q_1$ &\code{012233344}&\code{02 04 05 07 08 12 13 15 16 17 34 38 68}\\
$Q_2$ &\code{011223344}&\code{02 04 07 13 14 16 23 28 35 37 48 58 67 68}\\
$Q_3$ &\code{011223344}&\code{01 04 05 07 13 18 23 24 26 35 37 48 58 67 68}\\
$Q_4$ &\code{011223344}&\code{01 04 05 07 18 23 24 26 35 37 48 58 67 68}\\
$Q_5$ &\code{011223344}&\code{01 03 05 08 17 23 24 26 37 45 48 67 68}\\
$Q_6$ &\code{011223344}&\code{01 03 05 08 17 23 24 26 37 45 47 48 67 68}\\
\midrule
$T_1$ &\code{0011223344}&\code{06 08 09 13 14 17 19 26 27 29 36 38 46 48 56 57 59 78}\\
$T_2$ &\code{0011223344}&\code{03 06 07 08 12 13 17 19 25 26 28 34 35 46 47 48 57 59 69}\\
$T_3$ &\code{0011223344}&\code{05 06 08 09 13 16 17 19 25 26 28 29 34 35 38 46 47 49 57 78}\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Testing~\eqref{eq:spoke} on all $2^d$ assignments gives the indicated sets. The reverse bound and completeness are a finite calculation detailed in Section~\ref{sec:cert}. For orders $7,8,9,10$ the checker excludes every additional labeled graph blocking at least $1,2,3,6$ patterns, respectively. Padding with isolated vertices reduces smaller orders to seven and gives six blocked patterns at every order above ten.
\end{proof}

\begin{table}[h]
\centering\small
\caption{Labelings of the seven neighborhoods with $D=\{p_0\}$.}
\label{tab:u}
\medskip
\begin{tabular}{@{}llll@{}}
\toprule
Type&Labels&Edges&Spare\\
\midrule
$U_1$ &\code{01402312}&\code{01 04 07 12 23 25 37 45 56 67}&---\\
$U_2$ &\code{01142203}&\code{02 04 05 14 17 23 27 36 56 57}&---\\
$U_3$ &\code{01403042}&\code{01 07 12 15 16 23 34 45 46 47}&---\\
$U_4$ &\code{01304322}&\code{01 07 12 15 16 23 27 34 45 46 47}&---\\
$U_5$ &\code{00144213}&\code{04 07 12 15 17 23 24 36 37 45 56}&\code{45}\\
$U_6$ &\code{01130324}&\code{01 02 05 06 14 17 23 34 36 37 45 57}&\code{45}\\
$U_7$ &\code{01434032}&\code{01 03 06 12 14 23 27 35 45 46 57 67}&\code{46 57}\\
\bottomrule
\end{tabular}
\end{table}

In particular the uncolored type $U_1$ admits two different blocking counts. Every other type in Table~\ref{tab:u} has maximum one, since attaining two would force the underlying graph of $P$. The second table gives a representative with one blocked pattern for each type. It also indicates exactly which edges need extra protection when taking a minimal subgraph.

\newpage
\section{Prescribed degrees and equality}\label{sec:degreeproof}

The action of the $120$ label permutations on $\pat$ is transitive on $k$-subsets for every $k$. One direct check is to permute the first $k$ cycles, complementing each image if necessary to keep $01$ red. The distinct unordered image counts for $k=0,\ldots,6$ are
\[
                        1,\ 6,\ 15,\ 20,\ 15,\ 6,\ 1.
\]
This check is included in the verifier.

\begin{proof}[Proof of Theorem~\ref{th:degrees}]
Apply Proposition~\ref{prop:cover} to the other five classes. A union of six patterns requires $\sum_i b(d_i)\ge6$ by Lemma~\ref{lem:census}. Conversely choose subsets of $\pat$ of sizes $b(d_i)$ covering $\pat$, for example by taking successive runs of those lengths cyclically. Realize each subset by relabeling a maximizing example, using isolated vertices as needed. Take the disjoint union of these neighborhoods as $B$ and add one center for each prescribed neighborhood, adjacent to the entire corresponding vertex set. Proposition~\ref{prop:cover} gives the required graph.
\end{proof}

\paragraph{Retaining a neighborhood.}
If $G-e$ has an admissible coloring then every Ramsey subgraph of $G$ contains $e$. We can therefore protect a prescribed neighborhood by exhibiting such colorings for all its spokes and all its internal edges. When the sets $D$ partition $\pat$, losing any one pattern at any center suffices, provided that no other center gains that pattern. Deletion only shrinks blocking sets.

\begin{proof}[Proof of Corollary~\ref{co:optimal}]
The lower bounds follow from the degree formula. For $m\ge3$ use Theorem~\ref{th:main} with $m$ copies of $U_1$. For a singleton of degree ten the union condition forces all six patterns. Thus Table~\ref{tab:p} gives the multiplicities and the triangle counts, since each neighborhood edge gives exactly one triangle at the center. For each of $T_1,T_2,T_3$ take the one-center construction. Deleting a spoke lowers the degree to nine and deleting any internal edge loses a pattern by~\eqref{eq:spoke} (none of these three examples has a spare edge). Hence every minimal Ramsey subgraph retains the specified neighborhood.

For $m=2$, both degrees must be nine if neither exceeds nine. Each neighborhood must attain three patterns and the two triples must be complementary. Two copies of $Q_1$ with complementary triples achieve this. Each spoke is necessary by the order-eight bound, and neither copy has a spare edge. Restricting the six-coloring to a minimal Ramsey subgraph retains both centers.
\end{proof}

In fact each $Q_i$ occurs in such a pair in a minimal graph. To see this, give the second copy $Q_1$ the label permutation \code{01432} (images of $0,\ldots,4$), except use \code{13402} for $i=3$. The triple becomes $\{3,4,5\}$. For $i=1,2,5$ use disjoint copies. Otherwise the identifications from $Q_1$ into $Q_i$ are given below. Add no further cross edges.
\[
\begin{array}{ccl}
i & \text{spare edges of }Q_i & \text{identifications}\\
3 & 01,\ 05,\ 13,\ 58 & 5\mapsto0,\ 0\mapsto1,\ 7\mapsto3,\ 1\mapsto5,\ 2\mapsto8\\
4 & 58 & 4\mapsto5,\ 3\mapsto8\\
6 & 47 & 8\mapsto4,\ 3\mapsto7 .
\end{array}
\]
The shared subgraphs are induced, their labels agree, and each spare edge is essential in the other copy. Thus the same deletion argument protects both neighborhoods.

\newpage
\section{Realizing an entire class of degree-eight vertices}
\label{sec:class}

Necessity in Theorem~\ref{th:main} follows from the covering condition and the bounds after Table~\ref{tab:u}. The difficulty for sufficiency is that a direct cover may have redundant centers, and even a necessary center may have spare edges in its neighborhood. We use a linear chain in which every prescribed center is needed and the spare edges themselves transmit constraints.

\begin{center}
\includegraphics[width=.94\linewidth]{chain.pdf}
\end{center}
\vspace{-1em}

\subsection{Blocks and their interfaces}

A block consists of a labeled graph $B$, the graph $W$ supplied by Lemma~\ref{lem:force}, and zero, one or two new independent centers with their designated neighborhoods in $B$. Each block uses its own $W$. By Proposition~\ref{prop:cover} the possible edge colorings on $B$ are exactly the pullbacks of the patterns outside the union of the blocking sets and their reversals.

An interface is an induced matching of two edges in $B$ whose two \emph{label pairs} have exactly one label in common. Its bit is one when the two edge colors agree and zero otherwise. The edges are vertex-disjoint even when the labels overlap. For label pairs $a,b$ let $E(a,b)$ be the set of indices $j$ for which $p_j(a)=p_j(b)$. In each block the two interfaces, when present, have disjoint vertex sets. Unless a specific edge is designated, use fresh isolated edges in $B$ for the interfaces.

\paragraph{Ends and inversion.}
We need a choice of one or two centers blocking just the pair $\{0,1\}$, with every spoke and neighborhood edge protected in the following sense. Deleting any one of them must release at least one of the two patterns. A copy of $P$ works by Table~\ref{tab:p} and the order-seven bound. Section~\ref{sec:joins} gives a second choice using any two types from $U_2,\ldots,U_7$, repetitions allowed. All interface edges here are fresh.

Each end has one interface labeled $(01,12)$. Its equality set is $\{0,1\}$, so blocking this pair forces bit zero. For the inversion block, relabel the neighborhoods by \code{01423}, which sends the blocked pair to $\{4,5\}$. Give the left and right interfaces label pairs $(01,12)$ and $(01,13)$, respectively. Their equality sets are $\{0,1\}$ and $\{2,3\}$. The allowed bit pairs are precisely $(0,1)$ and $(1,0)$. Releasing either blocked pattern permits $(0,0)$.

\paragraph{Transmission without a center.}
A block consisting of the gadget for four isolated edges grouped into two interfaces, each labeled $(01,12)$, permits exactly $(0,0)$ and $(1,1)$. We may insert arbitrarily many such blocks between successive blocks of the chain.

\newpage
\subsection{One prescribed neighborhood per additional stage}

For each remaining vertex use one center with the labeling in Table~\ref{tab:u}. Its neighborhood blocks only $p_0$. Use the following interfaces, where $A$ and $B'$ are the respective equality sets. In the last two columns, an edge number means that this neighborhood edge serves as the \emph{first} edge of the indicated interface. A dash means that both edges are fresh.
\begin{center}
\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
Type&Left labels&Right labels&$A$&$B'$&Left edge&Right edge\\
\midrule
$U_1,\ldots,U_4$ &$(01,04)$&$(01,13)$&$\{0,2\}$&$\{2,3\}$&---&---\\
$U_5$ &$(24,02)$&$(01,02)$&$\{0,3\}$&$\{3,5\}$&\code{45}&---\\
$U_6$ &$(03,02)$&$(01,13)$&$\{0,2\}$&$\{2,3\}$&\code{45}&---\\
$U_7$ &$(34,04)$&$(02,04)$&$\{0,4\}$&$\{1,4\}$&\code{46}&\code{57}\\
\bottomrule
\end{tabular}
\end{center}
Each row has $A\setminus B'=\{0\}$. Thus the transition $(1,0)$ is forbidden while $(1,1)$ and $(0,0)$ are possible. Deleting a spoke or a nonspare neighborhood edge releases $p_0$, allowing $(1,0)$. Every spare edge appears at an interface.

\begin{proof}[Realization before imposing distances]
Use three copies of $U_1$ with labeling $P$ for the two ends and inversion whenever available. If $m_1<3$, use all $m_1$ copies this way and take $3-m_1$ disjoint pairs from the remaining list for the other positions, using Section~\ref{sec:joins}. The inequality guarantees enough entries. Put each leftover entry in its own stage. The order is left end, inversion, all stages, right end. It is permissible to have no stages.

Join successive blocks by identifying their facing interfaces edge for edge, adding no other edges. A permutation of the five labels on the next block matches the two ordered label pairs, since each pair of edges uses three labels with the same incidence. Match endpoints by label. The bit relations are unchanged by this renaming. These are free unions along induced matchings. Every clique lies in a block, each block stays induced, and we have a proper five-coloring away from the independent set of centers. Admissible colorings with equal bits glue along an interface, since reversing all edge colors in the next block if needed matches both edges. A consistent bit sequence therefore suffices for an admissible coloring.

The left end forces zero, inversion forces one, and no stage can decrease it to the required final zero. Hence the graph is Ramsey. We now show that every designated spoke and every internal neighborhood edge is indispensable.

If a deletion releases a pattern at the left end, use initial bit one and invert to zero. At the right end use final bit one. A release in the inversion block allows zero throughout. A release at an ordinary stage allows the unique drop from one to zero there. These colorings exist by the pullback observation after Proposition~\ref{prop:cover}. For a spare edge, its deletion leaves only one edge of the shared matching. Use bit one up to this interface after inversion, then zero on the other side. Choose the respective colorings before deletion on each side and restrict them. One global reversal on one side suffices to match the surviving edge.

Consequently every minimal Ramsey subgraph retains all the centers, spokes and neighborhood edges. The inherited coloring has precisely the desired sixth class. By inserting $L$ transmission blocks between successive blocks with centers, we keep centers in different blocks at distance at least $L$. Every path between them must cross the disjoint interfaces of the intervening blocks, and taking a subgraph cannot shorten a path. Section~\ref{sec:far} handles two centers in the same block.
\end{proof}

\newpage
\subsection{Witnesses using two centers}\label{sec:joins}

Here we supply the finite data used at the ends and the inversion. For every $2\le i\le j\le7$ take one $U_i$ and one $U_j$ on initially disjoint sets. Table~\ref{tab:joins} gives two new labelings and a partial identification. A word $uv$ in the last column identifies vertex $u$ of the \emph{second} copy with vertex $v$ of the \emph{first}. Use just the two edge sets after identification and give each copy its own center.

\begin{table}[h]
\centering\small
\caption{Two neighborhoods blocking $\{p_0,p_1\}$ with every required edge protected.}
\label{tab:joins}
\medskip
\begin{tabular}{@{}ccccc@{}}
\toprule
$i$&$j$&Labels of $U_i$&Labels of $U_j$&Second to first\\
\midrule
2&2&\code{10024413}&\code{10023314}&---\\
2&3&\code{10024413}&\code{10214123}&---\\
2&4&\code{03321104}&\code{03201244}&---\\
2&5&\code{03321104}&\code{00311432}&\code{45 57}\\
2&6&\code{01142203}&\code{01140423}&\code{46 53}\\
2&7&\code{10024413}&\code{12030134}&\code{42 50 67 75}\\
\addlinespace[2pt]
3&3&\code{10213124}&\code{10214123}&---\\
3&4&\code{01403042}&\code{01403422}&---\\
3&5&\code{10213124}&\code{11022304}&\code{46 54}\\
3&6&\code{03204021}&\code{03320241}&\code{43 52}\\
3&7&\code{02301034}&\code{04232031}&\code{41 55 66 74}\\
\addlinespace[2pt]
4&4&\code{02103144}&\code{02104133}&---\\
4&5&\code{04201233}&\code{00422143}&\code{45 54}\\
4&6&\code{02103144}&\code{02210134}&\code{43 52}\\
4&7&\code{04201233}&\code{04232031}&\code{42 53 67 74}\\
\addlinespace[2pt]
5&5&\code{11022403}&\code{11022304}&\code{34 43 57 75}\\
5&6&\code{00322134}&\code{03320241}&\code{40 54 75}\\
5&7&\code{00411342}&\code{02414013}&\code{42 51 64 75}\\
\addlinespace[2pt]
6&6&\code{02210143}&\code{02210134}&\code{04 40 55}\\
6&7&\code{10031342}&\code{14323120}&\code{45 54 67 71}\\
7&7&\code{02313014}&\code{02414013}&\code{47 55 66 74}\\
\bottomrule
\end{tabular}
\end{table}

For each row, the labels agree on the identified vertices and the identified subgraphs are isomorphic by the given map, including the nonedges. Thus both copies stay induced and the union is triangle-free. The first copy blocks only $p_0$, the second only $p_1$. Each edge spare in one copy is identified with a nonspare edge of the other. These are direct tests of at most $2^8$ spoke assignments per pattern per graph, included in the verifier.

For example, the last row identifies $4,5,6,7$ of the second copy with $7,5,6,4$ of the first. The edges on these four vertices of either copy are $45,46,57,67$. The spare edges $46,57$ of either copy correspond to $67,45$ in the other, both nonspare. Deleting a shared edge therefore releases at least one of $p_0,p_1$, even if the other copy keeps its own obstruction. Removing a spoke reduces one test to seven vertices and releases its pattern. This verifies the protection required for the two-center blocks.

\newpage
\subsection{Separating all prescribed vertices}\label{sec:far}

Transmission blocks already separate centers in different blocks. It remains to separate the two centers in a block from Section~\ref{sec:joins} without losing the protection supplied by their common edges. We use an equality sender, in the terminology of Ramsey theory, with a compatible five-coloring.

\begin{lemma}\label{lem:link}
For any two distinct labels $a,b$ and any $L\ge1$, there is a $K_4$-free graph with a proper five-coloring and two terminal edges, both labeled $ab$, inducing a matching at distance at least $L$. Its admissible colorings give exactly the two equal-color choices on the terminals. After one terminal edge is deleted, either color can be prescribed on the other.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:force} on two isolated edges with the same label pair. Both colors are possible by reversal. Concatenate $L$ copies along single terminal edges, matching the labels, with no further identifications. Equality propagates and equal choices glue. Any path from the first to the last terminal meets each successive pair of disjoint terminal sets, giving the distance bound. Restricting an intact coloring proves the deletion assertion.
\end{proof}

Keep the whole five-colored graph $W$ of the paired block, including its original overlapping copies in $B$ and its fresh interfaces. Omit the old centers. Take two \emph{new, mutually disjoint} copies of the labeled neighborhoods, disjoint also from $W$, and give each its own center. For each neighborhood edge $e$ of $B$ use the following rule.
\begin{itemize}
\item If it has just one new copy, join $e$ to that copy by a sender from Lemma~\ref{lem:link}.
\item If it has two new copies $e_i,e_j$, join $e$ to $e_i$ and $e_i$ to $e_j$ by two separate senders. Put a spare copy first whenever there is one. The second copy is then nonspare.
\end{itemize}
Each sender is attached along an induced matching in two different pieces. Its interior is fresh, and it contributes no edge directly between these pieces. Thus further attachments, even at previously used vertices, preserve inducedness, proper labeling away from the centers and $K_4$-freeness. Every triangle lies in a piece or a sender. The permitted patterns and interface bits are unchanged, since all copies of an edge have the same color and the senders extend any such choice.

Deleting a spoke or a nonspare edge in a new copy works as before. Use a released pattern on $W$ and on all remaining neighborhood edges. For senders incident with a deleted terminal, use the restriction property of Lemma~\ref{lem:link}. If instead a spare copy $e_i$ is deleted, use on $W$ a pattern lost by the other neighborhood when $e_j$ is removed. This pattern is already allowed at the first center. Solve the spoke test at the second center without $e_j$, then color $e_j$ to avoid a monochromatic triangle with those two spokes. This is possible because the neighborhood is triangle-free. The two senders at the missing $e_i$ can be colored independently, so the color on $e_j$ need no longer agree with that on $e$.

A path between the two centers must traverse a whole sender, even if it leaves and reenters the block through the interfaces, which lie in $W$. Apply the replacement to every paired block and insert $L$ transmission blocks between successive blocks with centers. The deletion arguments still apply. Taking a minimal Ramsey subgraph completes the distance assertion of Theorem~\ref{th:main}. The same replacement separates the two degree-nine centers of Section~\ref{sec:degreeproof}.

\newpage
\section{Verification of the finite classifications}\label{sec:cert}

Programs, certificates and replay instructions are available at
\href{https://doi.org/10.5281/zenodo.25687806}{doi:10.5281/zenodo.25687806}.

\subsection{Excluding all further maximizers}

Here is the complete reduction used for Lemma~\ref{lem:census}. For $n=7,8,9,10$ let $k=1,2,3,6$, respectively. Consider a labeled graph blocking at least $k$ patterns. By the label action in Section~\ref{sec:degreeproof}, we may require that it block $p_0,\ldots,p_{k-1}$. This normalization also covers graphs blocking \emph{more} than $k$ patterns. All five labels occur by~\eqref{eq:spoke}.

Write the five positive class sizes in label order. Keep the lexicographically least tuple in each orbit under permutations stabilizing the required pattern set. Give consecutive vertices to successive classes. There is one Boolean variable $z_{uv}$ for every pair of differently labeled vertices, true when the edge is present. Use the following three families of clauses.

\begin{enumerate}
\item For every triple of different labels, on vertices $u,v,w$, include
$\neg z_{uv}\lor\neg z_{uw}\lor\neg z_{vw}$.
\item For every required pattern $p$ and each of the $2^n$ spoke assignments $s$, include
\[
  \bigvee_{\substack{u<v,\ c(u)\ne c(v)\\
            s(u)=s(v)=p(c(u)c(v))}} z_{uv}.
\]
Thus every assignment is spoiled by some present edge.
\item Exclude each exact image of a listed maximizer of the given order, under the stabilizer and all bijections of corresponding label classes. For an image with edge set $J$, include the disjunction of $\neg z_e$ for $e\in J$ and $z_e$ for every other variable.
\end{enumerate}

The third family removes only the displayed graphs, including all their allowed copies. Its use of both signs matters because extra edges could give further maximizers. Distinct representatives have disjoint orbits. This is checked during image generation, since equivalent representatives blocking exactly the first $k$ patterns must be related by a label permutation in the stabilizer.

\begin{center}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$&$k$&Profiles&Input clauses&Excluded images&Proof steps&Reasons\\
\midrule
7&1&2&303&0&78&661\\
8&2&9&4,938&24&483&4,815\\
9&3&17&27,044&136&3,198&37,435\\
10&6&7&46,708&3,264&54,937&759,364\\
\midrule
&&35&78,993&3,424&58,696&802,275\\
\bottomrule
\end{tabular}
\end{center}

Every instance has a refutation by reverse unit propagation. The verifier regenerates the clauses. For each new clause it makes its literals false and checks the indicated earlier clauses in order. Each must force a new literal, except the last, which must be false. The new clause is therefore implied. The last derived clause is empty. The proof check uses only the Python standard library and takes no solver answers as input. The counts above sum over the instances at each order, with exclusions included in the input clauses.

\newpage
\subsection{Independent enumeration and the uncolored list}

A separate C++ implementation generates the maximal triangle-free graphs on each order. To justify the recursion, take a maximal triangle-free graph $M$, delete a vertex $v$ and complete the remainder to a maximal triangle-free parent. Every edge added in this completion must have both endpoints in $J=N_M(v)$. Indeed, a nonedge of $M$ has a common neighbor of its endpoints, and unless that neighbor was $v$ the nonedge cannot be filled. Conversely, try every subset $J$ in every parent, remove the edges inside $J$, add $v$ with neighborhood $J$, test maximality and discard isomorphic duplicates.

For orders seven through ten this gives $6,10,16,31$ maximal graphs, respectively. For each graph try all partitions into five nonempty parts and remove all edges within parts. Every properly labeled triangle-free graph is contained in one of these graphs with the same partition, by completing it before removing within-part edges. Blocking is monotone under edge addition. Thus one can descend by deleting edges while retaining the threshold. This enumeration tests~\eqref{eq:spoke} by the implication graph of a two-literal formula. It reproduces the four maxima and all the equality counts.

For completeness, a separate Python calculation checks the seven graphs without assuming a five-label pullback. At a vertex $x$ of a minimal $G\in\F$, any admissible coloring of $G-x$ must fail the spoke test at $x$. Its neighborhood is triangle-free. For each maximal triangle-free graph of order seven or eight, try arbitrary signs on the edges, up to simultaneous reversal. A signed edge rules out the vertex assignments giving both its ends that sign. Test whether these forbidden sets can cover every assignment and descend by edge deletion as above. There are no examples at seven vertices and exactly seven isomorphism classes at eight, matching Table~\ref{tab:u}. Isolated padding handles smaller orders. This recovers the necessary list of~\cite{Bikov} independently.

\paragraph{Scope.}
The constructions are finite existence proofs. The partite enlargement gives no small order estimate. In particular these results do not settle whether $F_e(3,3;4)<100$. A further question is to characterize degree lists of arbitrary color classes under the additional requirement of minimality.

\paragraph{Use of AI tools.}
OpenAI ChatGPT and Codex were used extensively to develop the arguments, search for the witnesses, write and test the programs, generate certificates and draft the manuscript.

\end{document}